\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,top=.92in,bottom=.94in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage{tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A symplectic homotopy S2 x S2 and surgeries on its fixed torus},
 pdfsubject={Anti-symplectic involutions and torus surgery in dimension four}}
\newcommand{\SW}{\operatorname{SW}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\TT}{\mathbb T}
\newcommand{\dd}{\mathrm d}
\newcommand{\PD}{\operatorname{PD}}

\newcommand{\Arg}{\operatorname{arg}}
\newcommand{\sign}{\operatorname{sign}}

\newcommand{\cD}{\mathcal D}
\newcommand{\pants}{P}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\numberwithin{equation}{section}
\title{A symplectic homotopy \(S^2\times S^2\)\\
and surgeries on its fixed torus}
\author{P. B.Kronheimer}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a symplectic form of negative first Chern degree on a
homotopy \(S^2\times S^2\). An involution reverses the form and fixes a
torus. Two punctured elliptic curves join to give a symplectic surface
of genus nine representing the canonical class. The classification of ruled
symplectic surfaces then distinguishes this manifold from the standard
product. Surgery on the fixed torus gives infinitely many further
smooth structures on \(S^2\times S^2\). Their small-chamber
Seiberg--Witten invariants have absolute values \(3,7,11,\ldots\).
Each filled manifold is a double cover of a homotopy four-sphere
branched along a torus.
\end{abstract}

\section{Introduction}\label{sec:intro}
We construct a symplectic form of negative first Chern degree on a
smooth four-manifold \(Y\) homeomorphic to \(S^2\times S^2\).
Every symplectic form on the standard product has positive first
Chern degree, so the smooth structure of \(Y\) is exotic.
An involution \(\sigma\) reverses the form. Its fixed set is a
Lagrangian torus \(\widetilde F\). By surgery on this torus we obtain
infinitely many further exotic smooth structures on \(S^2\times S^2\).

The manifold \(Y\) and its involution come from a Lean construction
by Levent Alpöge in collaboration with an internal version of Claude
at Anthropic \cite{archive}. Alpöge shared the code with a group of
topologists, who posted it with his permission. In that construction,
surgery on the image of \(\widetilde F\) in the quotient \(Y/\sigma\)
gives the homotopy four-sphere described in the accompanying outline
\cite{outline}. Our proof that \(Y\) is simply connected uses the
archive's meridian theorem (Section~\ref{sec:top}). The proof that
\(Y\) is exotic uses the classification of ruled symplectic
four-manifolds and is independent of the archive's nonabelian
monopole invariant.

\begin{theorem}\label{thm:main}
The manifold \(Y\) is homeomorphic to \(S^2\times S^2\). It admits
a symplectic form \(\omega\) for which
\[
             \sigma^*\omega=-\omega,\qquad
             c_1(Y,\omega)\cdot[\omega]<0 .
\]
The fixed torus is Lagrangian. The canonical class is Poincaré dual
to a connected embedded symplectic surface of genus nine and
self-intersection eight. In particular \(Y\) is an exotic
\(S^2\times S^2\).
\end{theorem}

Here \(c_1(Y,\omega)=c_1(TY,J)\) for any \(\omega\)-compatible almost
complex structure, and the canonical class is \(K_\omega=-c_1(Y,\omega)\).
The degree is evaluated in the orientation of \(\omega^2\).
By the classification of Lalonde and McDuff \cite{LM}, a symplectic
form on the standard \(S^2\times S^2\) is equivalent under a
diffeomorphism to a product form. For sphere areas \(a,b>0\) the
product has first Chern degree \(2(a+b)\). This proves the last
assertion of the theorem once the form and its degree are known.

In the plane, take a quadrilateral and blow up its four vertices and
the intersection of its diagonals. Remove the proper transforms of
the six lines and the four vertex exceptional curves. The result
is the open surface \(U\) of Section~\ref{sec:surface}.
Two copies of \(U\) supply the main pieces of \(Y\).
The divisor diagram and the face identifications in
Sections~\ref{sec:surface} and~\ref{sec:glue} describe the smooth
construction. A plane cubic through the five points gives an elliptic
curve on the blowup. One such curve from each copy, punctured in
eight places, supplies the canonical surface. To construct the form
we match logarithmic forms at the crossings, then extend over the
complements of the divisor tubes. The local matching problem was
also considered in \cite{corner}. Section~\ref{sec:necks} gives
the matrices and derives their compatibility with the attaching maps.

Let \(m\) denote a meridian of the fixed torus and \(\ell\) the
Lagrangian push-off of the circle that runs once around its base
oval. Their orientations are specified in Section~\ref{sec:surgery}.
For \(n\geq0\), fill the exterior of the fixed torus so that
\((4n-1)m-2n\ell\) bounds a meridian disk, and call the result
\(N_n\). Thus \(N_0=Y\).

\begin{theorem}\label{thm:family}
Each \(N_n\) is homeomorphic to \(S^2\times S^2\). Its oriented
diffeomorphism type determines the number \(\lvert4n-1\rvert\) as
the absolute value of its small-chamber Seiberg--Witten invariant
for either characteristic class of square eight. For \(n\geq1\)
the surgery orientation admits no symplectic form. These fillings
give infinitely many exotic smooth structures on \(S^2\times S^2\),
even up to unoriented diffeomorphism.

The involution extends over each filling, and its quotient \(X_n\)
is a homotopy four-sphere. At \(n=1\) this quotient is the
four-sphere filling of \cite{archive}.
\end{theorem}

The computation uses three auxiliary Luttinger surgeries, Taubes's
theorem and the torus surgery formula of Morgan, Mrowka and Szabó.
It distinguishes the smooth structures of the covers. The question
of the smooth type of \(X_1\) belongs to the four-sphere construction
of \cite{archive}.

\subsection*{Acknowledgements}
This work was funded by a grant from the Simons Foundation
[\#14760-09, P.B.K.], as part of the \emph{Simons Collaboration
on New Structures in Low-Dimensional Topology}. PBK thanks the Simons
Foundation for arranging access to ChatGPT and OpenAI for a grant
of access through its \emph{ChatGPT for Academic Researchers} program.

Zoltán Szabó suggested the extension to an infinite
family of exotic smooth structures on \(S^2\times S^2\)
(Theorem~\ref{thm:family}). Fable 5.2 produced the working
note~\cite{corner} on the local matching of symplectic forms.
In response to PBK's questions, ChatGPT proposed arguments for the
symplectic construction and the torus surgeries, wrote code for
the gluing calculations, and drafted the manuscript.

\section{The five-point blowup and its divisor}\label{sec:surface}
In the complex projective plane choose two lines \(\ell_0,\ell_\infty\)
meeting at \(o\). Mark two further points \(p_0,p_2\) on \(\ell_0\)
and two points \(p_1,p_3\) on \(\ell_\infty\), all distinct. Regard the
four \(p_j\) as the vertices, in cyclic order, of a quadrilateral. The
two chosen lines are its diagonals. Blow up the five points
\(o,p_0,p_1,p_2,p_3\) to obtain \(Z\). Each diagonal passes through
three centers, so its proper transform has square \(1-3=-2\).
The two proper transforms \(C_0,C_\infty\) are disjoint because their
intersection \(o\) was blown up. Contract them. The resulting surface
\(S\) has two ordinary double points \(s_0,s_\infty\), the images of
\(C_0,C_\infty\), respectively. Locally each is
\(\C^2/\{(x,y)\sim(-x,-y)\}\).

Write \(V_j\subset S\) for the image of the exceptional curve over
\(p_j\). The proper transforms of the sides
\(p_0p_1,p_1p_2,p_2p_3,p_3p_0\) give four more curves on \(S\),
which we denote by \(H_2,H_3,H_0,H_1\), respectively. All eight are
smooth rational curves. Their union and its complement are
\[
             \cD=\bigcup_{j=0}^{3}(H_j\cup V_j),\qquad
             U=S\setminus\cD .
\]
At each blown-up vertex the two sides meet the exceptional curve in
two distinct points. Following the four sides and the four exceptional
curves therefore gives an eight-cycle. In particular \(\cD\) is connected.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.14,x=1.02cm,y=1cm,font=\normalsize,line join=round,line cap=round]
 \begin{scope}[xshift=-3.4cm]
  \node at (0,2.05) {\(\PP^2\)};
  \draw[thick] (-1.62,-1.02) rectangle (1.62,1.02);
  \draw[densely dashed] (-1.86,-1.17)--(1.86,1.17);
  \draw[densely dashed] (-1.86,1.17)--(1.86,-1.17);
  \foreach \x/\y in {-1.62/-1.02,1.62/-1.02,1.62/1.02,-1.62/1.02,0/0}
     \fill (\x,\y) circle (1.7pt);
  \node[below left] at (-1.60,-1.01) {\(p_0\)};
  \node[below right] at (1.60,-1.01) {\(p_1\)};
  \node[above right] at (1.60,1.01) {\(p_2\)};
  \node[above left] at (-1.60,1.01) {\(p_3\)};
  \node[below,fill=white,inner sep=.8pt] at (0,-.10) {\(o\)};
  \node[fill=white,inner sep=1pt] at (.81,.56) {\(\ell_0\)};
  \node[fill=white,inner sep=1pt] at (-.83,.57) {\(\ell_\infty\)};
 \end{scope}
 \begin{scope}[xshift=2.90cm]
  \node at (0,2.05) {\(S\)};
  \draw[thick] (-1.42,-1.48)--(1.42,-1.48)--(2.42,-.52)
     --(2.42,.52)--(1.42,1.48)--(-1.42,1.48)--(-2.42,.52)
     --(-2.42,-.52)--cycle;
  \draw[densely dashed] (-1.92,-1.00) .. controls (-.93,-.34)
     and (.93,-.34) .. (1.92,-1.00);
  \node[above,inner sep=1pt] at (0,-.50) {\(E_*\)};
  \foreach \x/\y in {-1.42/-1.48,1.42/-1.48,2.42/-.52,2.42/.52,1.42/1.48,-1.42/1.48,-2.42/.52,-2.42/-.52}
     \fill (\x,\y) circle (1.55pt);
  \foreach \x/\y in {-1.92/-1,1.92/-1,1.92/1,-1.92/1}
     \fill (\x,\y) ++(0,.095)--++(.095,-.095)--++(-.095,-.095)--++(-.095,.095)--cycle;
  \foreach \x/\y in {0/1.48,0/-1.48,-2.42/0,2.42/0}
     \draw[fill=white] (\x,\y) circle (2pt);
  \node[above right,inner sep=1.5pt] at (.66,1.49) {\(H_0\)};
  \node[below right,inner sep=1.5pt] at (.66,-1.49) {\(H_2\)};
  \node[left,inner sep=2.5pt] at (-2.42,-.13) {\(H_1\)};
  \node[right,inner sep=2.5pt] at (2.42,-.13) {\(H_3\)};
  \node[below left,inner sep=1.5pt] at (-1.97,-1.01) {\(V_0\)};
  \node[below right,inner sep=1.5pt] at (1.97,-1.01) {\(V_1\)};
  \node[above right,inner sep=1.5pt] at (1.97,1.01) {\(V_2\)};
  \node[above left,inner sep=1.5pt] at (-1.97,1.01) {\(V_3\)};
  \node[right,inner sep=2.5pt] at (-1.89,-1.07) {\(s_0\)};
  \node[left,inner sep=2.5pt] at (1.89,-1.07) {\(s_\infty\)};
  \node[left,inner sep=2.5pt] at (1.89,1.00) {\(s_0\)};
  \node[right,inner sep=2.5pt] at (-1.89,1.00) {\(s_\infty\)};
  \node[below,inner sep=2.5pt] at (0,1.48) {\(d_{02}\)};
  \node[above,inner sep=2.5pt] at (0,-1.48) {\(d_{02}\)};
  \node[right,inner sep=3pt] at (-2.42,0) {\(d_{13}\)};
  \node[left,inner sep=3pt] at (2.42,0) {\(d_{13}\)};
 \end{scope}
\end{tikzpicture}
\caption{The five blowup centers and the divisor \(\cD\) on \(S\).
Each solid side of the octagon represents a whole projective line.
Its vertices are eight distinct transverse intersections. Repeated
point labels denote a single point of \(S\). The diamonds mark the
two singularities, and the open circles mark the two intersections
of opposite \(H\)'s. The dashed curve \(E_*\) comes from the blowup at \(o\).}
\label{fig:divisor}
\end{figure}

There are four further intersections, each drawn twice in
Figure~\ref{fig:divisor}. Contracting the first diagonal brings
\(V_0\) and \(V_2\) together at \(s_0\), and contracting the second
brings \(V_1\) and \(V_3\) together at \(s_\infty\). The opposite
sides of the plane quadrilateral meet on the line at infinity in the
drawing. They give \(d_{02}=H_0\cap H_2\) and \(d_{13}=H_1\cap H_3\).
Thus ten of the twelve intersections are transverse crossings in the
smooth locus of \(S\). The fifth exceptional curve \(E_*\), over
\(o\), met both diagonals in \(Z\). Its image in \(S\) meets \(\cD\)
only at \(s_0,s_\infty\), so \(U\) contains \(E_*\) with these two
points removed.

\subsection{The end of the complement}\label{sub:end}
The eight components of \(\cD\) give eight faces of a single end of
\(U\). To see this, return to the smooth surface \(Z\). The full inverse
image of \(\cD\) is the union of the eight proper transforms and the
two contracted curves \(C_0,C_\infty\). Remove a small open regular
neighborhood of this union and round the corners. The remaining
compact four-manifold has interior diffeomorphic to \(U\).

Its boundary can be read from Figure~\ref{fig:divisor}. Each of the
eight components meets three others. Delete three small disks from
each component at these points, leaving a pair of pants. The normal
circles over this pair of pants form a three-dimensional boundary
piece, called the \emph{face} \(H_j\) or \(V_j\). Each face is a circle
bundle over a pair of pants and has three boundary tori. At a smooth
crossing each normal circle is a circle around a puncture on the
other face. The two meridians form a basis on their common torus.
At \(s_0,s_\infty\) the angular torus is the quotient by simultaneous
half-rotation in the two angles. The two meridians now generate a
sublattice of index two. The resolution separates the branches by a
\((-2)\)-sphere. Deleting disks about its two intersection points
leaves an annulus whose normal circle bundle is the
\(\TT^2\times[0,1]\) connecting the two faces. The boundary
is therefore connected, and shrinking the neighborhood gives
connected collars arbitrarily far out in \(U\).

The lines through \(o\) give another description of the same
complement. Blowing up \(o\) makes this pencil a map to the projective
line of directions, with section \(E_*\). The fibers over the two
diagonal directions are removed with \(\cD\). Each other fiber is a
projective line punctured by the four sides. The punctures are
distinct except in the two directions through \(d_{02}\) and \(d_{13}\),
where two coincide. This pencil gives the coordinates on the tubes in
Section~\ref{sec:coordinates}.

\section{Gluing two copies of the complement}\label{sec:glue}
Truncate two copies \(U_+,U_-\) along the end just described. Over
each interior point of a pair of pants the boundary carries a normal
circle to the divisor. To glue two faces, match the circle fibers
over a map of their bases and reverse the transverse collar interval. There
are sixteen faces in the two copies, paired as in
Figure~\ref{fig:pairings}. The pairings are those of
\cite{archive}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.10cm,y=1cm,font=\small,line cap=round]
 \fill[black!5,rounded corners=2pt] (-1.38,.50) rectangle (8.30,1.09);
 \fill[black!5,rounded corners=2pt] (-1.38,-1.09) rectangle (8.30,-.50);
 \node at (-.91,.795) {\(U_+\)};
 \node at (-.91,-.795) {\(U_-\)};
 \foreach \y in {.795,-.795}{\draw[semithick] (.27,\y)--(.84,\y);}
 \draw[semithick] (2.52,.58)--(3.52,-.58);
 \draw[semithick,preaction={draw=white,line width=3.5pt}] (3.52,.58)--(2.52,-.58);
 \foreach \x in {4.86,5.86,6.86,7.89}{\draw[semithick] (\x,.58)--(\x,-.58);}
 \node[font=\scriptsize,right,inner sep=2pt] at (6.86,0) {twist};
 \foreach \y in {.795,-.795}{
  \foreach \x/\lab in {.08/V_0,1.03/V_1,2.52/H_0,3.52/H_1,4.86/V_2,5.86/V_3,6.86/H_2,7.89/H_3}
   \node at (\x,\y) {\(\lab\)};
 }
\end{tikzpicture}
\caption{The eight pairs of faces. Two identifications take place
within a copy of \(U\), and six join the two copies. The \(H_2\)
identification includes a Dehn twist on the base.}
\label{fig:pairings}
\end{figure}

Within each copy join \(V_1\) to \(V_0\) by a map preserving the
orientation of the base and reversing that of the normal circle.
The punctures at \(H_2,H_3,V_3\) on \(V_1\) go to those at
\(H_2,V_2,H_1\) on \(V_0\), respectively. Across the copies join
\(H_0\) to \(H_1\) in both directions. The base map is a reflection
matching the punctures at \(V_2,V_3,H_2\) with those at \(V_3,V_0,H_3\),
and the normal circle makes a half-turn.

The four remaining faces are joined to their namesakes in the other
copy. For \(j=2,3\) the reflection on \(V_j\) fixes the puncture at
\(H_{j+2}\) and exchanges the other two, with subscripts read modulo
four. It is accompanied by a half-turn of the normal circle. On
\(H_3\) the reflection fixes the puncture at \(H_1\) and exchanges
those at \(V_1,V_2\). It preserves the normal angle in the framing
of Section~\ref{sec:coordinates}.

The attachment on \(H_2\) takes a different form. Two boundary
circles of its pair of pants abut \(V_0\) and \(V_1\).
Joining these faces to each other joins the two boundary circles of
the base, producing a once-punctured torus. Let \(a\) go once across
the joined ends in the radial direction, and let \(b\) follow the
angular circle. Going around \(a\) gives a half-turn of the original
normal circle. The gluing to the opposite copy reflects the radial
direction and includes one Dehn twist about \(a\). With the
orientations used below its action on the base sends \(a\) to
\(-a\) and \(b\) to \(b-a\). The circle framings and the maps over
the boundary tori are specified in Section~\ref{sec:coordinates}.

\subsection{The four torus neighborhoods}\label{sub:caps}
Near an intersection of two components the two normal angles
parametrize a torus. Suppress the angles for a moment and draw the
two log radii in a plane. Starting at \(V_3\cap V_1\) in \(U_+\), cross
the \(V_1\) face to reach \(V_0\cap H_1\) in the same copy. Cross \(H_1\)
to reach \(H_0\cap V_3\) in \(U_-\), then cross \(V_3\) to return to the
start. The three resulting regions surround a disk, as in
Figure~\ref{fig:torus}. The angular torus extends as a product over
this disk. The piece attached here is therefore
\(\TT^2\times D^2\), which we shall call a \emph{cap}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.08cm,y=1.08cm,font=\small,line join=round]
 \fill[black!6] (-3,1.6) rectangle (3,-1.6);
 \fill[white] (-.46,-.46) rectangle (.46,.46);
 \draw (-3,1.6) rectangle (3,-1.6);
 \draw (-.46,-.46) rectangle (.46,.46);
 \draw[dashed] (-.64,-.64) rectangle (.64,.64);
 \draw (.115,.46)--(.4,1.6);
 \draw (.23,-.46)--(.8,-1.6);
 \draw (-.46,-.46)--(-1.6,-1.6);
 \fill (0,0) circle (1.25pt);
 \node at (1.78,.12) {\((V_3,V_1)_+\)};
 \node at (-1.60,.61) {\((V_3,H_0)_-\)};
 \node at (-.23,-1.24) {\((V_0,H_1)_+\)};
\end{tikzpicture}
\caption{One torus neighborhood in the plane of logarithmic radii.
The three labeled regions come from the two copies of \(U\).
The new chart covers the inner square and overlaps the three regions
out to the dashed square. The central dot represents a whole torus.}
\label{fig:torus}
\end{figure}

The second attachment uses \(V_0\cap V_2\) and \(V_1\cap H_3\) in
\(U_+\) and \(V_2\cap H_3\) in \(U_-\). Exchanging the two signs gives
two further attachments, four in all. These account for twelve of
the twenty-four crossing regions. At each of the four attachments
one can extend the three sectors of Figure~\ref{fig:torus} to the
central torus, drawing a transverse angle of \(2\pi/3\) in each.
The face identifications cover the other crossings. At an ordinary
fourfold meeting, four quadrants fill a transverse disk.

On \(H_2\), the two cuffs joined by \(V_1\sim V_0\) form a seam in the
once-punctured torus. Where the attaching map aligns the seams of
the two copies, each copy contributes two quadrants. Where the Dehn
twist carries one seam into the interior of the opposite face, the
two quadrants on the first side meet a half-disk on the other
(Figure~\ref{fig:transverse}).

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
  every node/.style={text=black!88},
  rim/.style={draw=black!85,line width=.65pt}]
 \definecolor{positivepiece}{HTML}{E8F1F4}
 \definecolor{negativepiece}{HTML}{F8EFDF}
 \begin{scope}
   \fill[positivepiece] (0,0) circle (1.13);
   \fill[negativepiece] (0,0)--(180:1.13)
      arc[start angle=180,end angle=360,radius=1.13]--cycle;
   \draw[rim] (-1.13,0)--(1.13,0);
   \draw[rim] (0,-1.13)--(0,1.13);
   \draw[rim] (0,0) circle (1.13);
   \foreach \a/\signlabel in {45/+,135/+,225/-,315/-}
     \node at (\a:.76) {\(U_{\signlabel}\)};
   \node at (0,-1.54) {\(4\cdot\tfrac{\pi}{2}\)};
 \end{scope}
 \begin{scope}[xshift=3.57cm]
   \fill[positivepiece] (0,0) circle (1.13);
   \fill[negativepiece] (0,0)--(330:1.13)
      arc[start angle=330,end angle=450,radius=1.13]--cycle;
   \foreach \a in {90,210,330} \draw[rim] (0,0)--(\a:1.13);
   \draw[rim] (0,0) circle (1.13);
   \foreach \a/\signlabel in {150/+,270/+,30/-}
     \node at (\a:.77) {\(U_{\signlabel}\)};
   \node at (0,-1.54) {\(3\cdot\tfrac{2\pi}{3}\)};
 \end{scope}
 \begin{scope}[xshift=7.14cm]
   \fill[positivepiece] (0,0) circle (1.13);
   \fill[negativepiece] (0,0)--(180:1.13)
      arc[start angle=180,end angle=360,radius=1.13]--cycle;
   \draw[rim] (-1.13,0)--(1.13,0);
   \draw[rim] (0,0)--(0,1.13);
   \draw[rim] (0,0) circle (1.13);
   \foreach \a/\signlabel in {45/+,135/+,270/-}
     \node at (\a:.76) {\(U_{\signlabel}\)};
   \node at (0,-1.54) {\(\tfrac{\pi}{2}+\tfrac{\pi}{2}+\pi\)};
 \end{scope}
\end{tikzpicture}
\caption{Transverse disks at a corner of \(U_+\) or \(U_-\).
The left and right disks show the two possibilities along the seam on
\(H_2\). The middle disk meets the central torus of a cap.
The angles are schematic.}
\label{fig:transverse}
\end{figure}

Denote the resulting manifold by \(Y\). Interchanging the two copies
of \(U\) and the opposite copies of each cap induces the involution
\(\sigma\). The following result is used for the particular framings
and collars described in Section~\ref{sec:coordinates}.

\begin{proposition}[The smooth gluing of \cite{archive}]\label{prop:input}
For these choices and sufficiently small gluing radii, \(Y\) is a closed
connected smooth four-manifold. Each of the six open pieces maps to
\(Y\) by a local diffeomorphism. The fixed set \(\widetilde F\) of
\(\sigma\) is a single torus with an equivariant normal neighborhood
\((x,z)\mapsto(x,-z)\) on \(\TT^2\times D^2\).
\end{proposition}

The marked model and its normal half-turn are given by
\nolinkurl{existsQuotientModel} in the archive module
\texttt{QuotientModelExistence}. The fixed torus can be seen on the \(H_2\) and \(H_3\) faces. For
each angular value on the \(H_2\) base the reflected radial circle
has two fixed points. The Dehn twist interchanges them in one turn
of the angle. Together they trace a single closed curve of class
\(-a+2b\), continued through \(H_3\) at the puncture. The unit circle
in the face's normal coordinate over this curve gives \(\widetilde F\).
Equation~\eqref{eq:flatfold} gives the fold in angular coordinates.
Write \(q:Y\to
Q=Y/\sigma\) and \(F=q(\widetilde F)\). On a normal disk the quotient
map is \(z\mapsto z^2\).

\section{The topology of the double cover}\label{sec:top}
\begin{theorem}[Peripheral calculation of \cite{archive}]\label{thm:meridian}
The group \(\pi_1(Q\setminus F)\) is generated by a meridian \(\mu\).
Let \(b\) be the push-off of the closed base oval of \(F\), traversed
once with the fiber angle and the marked normal argument held fixed.
With the orientations of the marked tube, \(b=\mu^4\) in this group.
\end{theorem}

Here \(b\) denotes the longitude of the entire fixed oval. In the
punctured-torus diagram of Section~\ref{sec:glue}, that oval winds
twice in the angular direction. The distinction matters in computing
the surgery slope.

We use the identity filling in \cite{archive}. Its cyclicity statement is
\nolinkurl{fillingMeridianGenerates}. For the longitude, the construction
\nolinkurl{existsSkeletonWithMeridianExponent_holds} in
\texttt{MeridianSkeleton} gives meridian sign \(-1\), circle-loop
sign \(+1\) and base meridian exponent \(4\). In the module
\texttt{MeridianLoopGenerates}, the proof of
\nolinkurl{mem_zpowers_meridianLoop_of_surjective} computes
the holonomies of the normal half-turn upstairs and of a full
turn of the second torus angle at constant normal argument.
In the universal cover these are \(\mu\) and \(\mu^4\), respectively.
Only this peripheral calculation and the smooth marked model
of Proposition~\ref{prop:input} are imported from the archive.

\begin{proposition}\label{prop:top}
The four-manifold \(Y\) is homeomorphic to \(S^2\times S^2\).
\end{proposition}
\begin{proof}
The double cover over \(Q\setminus F\) corresponds to the character
sending \(\mu\) to \(1\in\Z/2\). By Theorem~\ref{thm:meridian} its
kernel is generated by \(\mu^2\). In the normal coordinate \(z\mapsto z^2\)
the lift of \(\mu^2\) bounds a disk in \(Y\). Since every loop can be
moved off a surface in a four-manifold, it follows that
\(\pi_1(Y)=1\). The same argument downstairs kills \(\mu\) itself, so
\(\pi_1(Q)=1\).

Compute the Euler characteristic on the five-point blowup \(Z\),
where the deleted divisor has ten rational components. There are
eight vertex--side intersections, two intersections of opposite
sides and four points where a vertex exceptional curve meets a
diagonal. These fourteen double points are distinct. Additivity of
Euler characteristic with compact supports gives
\[
        \chi_c(U)=(3+5)-(10\cdot2-14)=2 .
\]
Over the interior of a face the excised tube, its collar and the gluing hypersurface
have a free normal circle. At the crossings the cuts in the log
moduli have two-torus fibers, as do the four added neighborhoods and
their attaching regions. For the twisted \(H_2\) face the
base map is independent of the normal angle and the identification
commutes with its circle action. Thus every term from these cuts and
attachments has Euler characteristic zero. One may apply additivity
successively to the face pairs, the folds and the torus neighborhoods. We obtain
\[
              \chi(Y)=2\chi_c(U)=4,\qquad
              \chi(Q)=\tfrac12\{\chi(Y)+\chi(F)\}=2 .
\]
The second equality is the branched double cover formula, since
\(F\) is a torus.

The complex orientations agree across the charts. In each face map
both factor orientations are preserved or both are reversed, and
the involution preserves the resulting orientation. Thus \(Y\) and
\(Q\) are closed oriented simply connected four-manifolds. By
duality their second integral homology groups are free of ranks two
and zero, respectively. In particular \(Q\) is a homology
four-sphere, hence a homotopy four-sphere by Hurewicz and Whitehead.
The exact sequence of \((Q,Q\setminus F)\) and the Thom isomorphism give
\(H_1(Q\setminus F;\Z)=\Z\), generated by \(\mu\). Thus the cyclic
group in Theorem~\ref{thm:meridian} is infinite.

To see that the intersection form of \(Y\) is even, orient the branch torus and
its normal planes. The local squaring map on these planes gives
\[
       2\PD_Y[\widetilde F]=q^*\PD_Q[F]=0 .
\]
This follows by pulling back the integral normal Thom class.
As \(H^2(Y;\Z)\) is torsion-free, \(\PD_Y[\widetilde F]=0\).
On the complement of \(\widetilde F\) the tangent bundle is pulled
back from \(Q\setminus F\). Since \(H^2(Q;\Z/2)=0\), its second
Stiefel--Whitney class vanishes there. The kernel of restriction
\(H^2(Y;\Z/2)\to H^2(Y\setminus\widetilde F;\Z/2)\) is generated by
the mod-two dual of \(\widetilde F\), again by the Thom isomorphism.
Thus \(w_2(Y)=0\).

An even unimodular binary form is hyperbolic. Indeed its determinant
\(4ac-b^2\) is \(-1\bmod 4\), so it equals \(-1\). The quadratic
polynomial \(ax^2+bxy+cy^2\) has discriminant one and admits a
primitive isotropic vector \(e\). Choose \(f\) with \(e\cdot f=1\)
and replace it by \(f-(f^2/2)e\). In the resulting basis the form is
\(\mat0110\). Freedman's classification applies since \(Y\) is smooth
and simply connected \cite{Freedman}.
\end{proof}

\section{Coordinates for the gluing}\label{sec:coordinates}
\subsection{The pencil and its projective model}\label{sec:pencil}
The four vertices of the quadrilateral form a projective frame.
Choose homogeneous coordinates \([T:V:H]\) in which
\[
\begin{array}{c|ccccc}
     &p_0&p_2&p_1&p_3&o\\ \hline
     &[0:0:1]&[0:1:1]&[1:1:0]&[1:0:0]&[0:1:0].
\end{array}
\]
The diagonals are \(T=0\) and \(H=0\). On the other members of the
pencil through \(o\) put \(t=T/H\) and \(v=V/H\). Here
\(t\in\C^*=\C\setminus\{0\}\) gives the direction, and \(v\) is an
affine coordinate along the line. The point \(v=\infty\) is supplied
by \(E_*\). In these coordinates \(H_0,H_1,H_2,H_3\) are the four
sections \(v=1,0,t,t+1\), respectively. Thus
\begin{equation}\label{eq:U}
 U=\{(t,v)\in\C^*\times\PP^1\mid v\notin\{0,1,t,t+1\}\}.
\end{equation}
The fiber through \(d_{02}\) has \(t=1\), and the fiber through
\(d_{13}\) has \(t=-1\).

The cubics through the five blowup centers give the anticanonical
embedding of \(S\) as an intersection of two quadrics in \(\PP^4\).
Appendix~\ref{app:quartic} gives the equations. A general hyperplane
section is the proper transform of a smooth plane cubic. Its square
is \(9-5=4\), and its genus is one. It meets each vertex exceptional
curve once. On each side of the quadrilateral two of the three
intersections with the cubic are blowup centers, leaving one
intersection with the proper transform. On each diagonal all three
are blowup centers, so the section misses the two singular points
of \(S\). In particular every component of \(\cD\) has hyperplane
degree one.

\subsection{Coordinates near the lines}\label{sub:tubes}
Write \(\pants=\PP^1\setminus\{0,1,\infty\}\) for the interior of a
pair of pants. On each of the eight lines choose a coordinate \(w\)
which sends its three intersections to \(0,\infty,1\) in the order
given below. Subscripts are read modulo four. The table assigns
coordinates to the incidences in Figure~\ref{fig:divisor}.
\begin{equation}\label{eq:neighbors}
\begin{array}{c|ccc}
 &0&\infty&1\\ \hline
 V_j&H_{j+1}&H_{j+2}&V_{j+2}\\
 H_j&V_{j+2}&V_{j+3}&H_{j+2}.
\end{array}
\end{equation}

Over the punctured part of each line take a small tubular neighborhood.
Write its coordinates as \((p,w)\), where \(w\) specifies the point on
the line and \(p\) ranges over a normal disk. In \(U\) its center
\(p=0\) has been removed. Fix the eight charts
\(\Psi_D:(p,w)\mapsto(t,v)\) given in Appendix~\ref{app:choices} and
write \(r_0\) for their fixed radius parameter.

Near a crossing we use a coordinate \(z\) vanishing at the puncture
of the base. On a vertical line these coordinates at \(0,\infty,1\) are
\[
 z_0(w)=\frac{2w}{2-w},\qquad z_\infty(w)=\frac{2}{2w-1},\qquad
 z_1(w)=\frac{2(w-1)}{w+1}.
\]
On a horizontal line they are \(w,1/w,z_1(w)\). The small tubes
overlap in pairs at the twelve crossings of \eqref{eq:neighbors}.
In terms of \((p,z)\) on the first line, the coordinates \((p',z')\)
on the second are
\begin{equation}\label{eq:corners}
\begin{array}{ll@{\quad}ll}
 V(\infty)\to H(0)& (z,p)&V(0)\to H(\infty)&(pz,-p)\\
 V(1)\to V(1)&(p,p^2/z)&H(1)\to H(1)&(-z,-p).
\end{array}
\end{equation}
The notation \(V(i)\) or \(H(i)\) specifies the puncture of the
source or target. These formulas also follow by substitution
in \eqref{eq:twocharts}. At an index-two crossing use coordinates
\((x,y)\) modulo \((x,y)\mapsto(-x,-y)\), with
\(p=xy,\ z=y^2,\ z'=x^2\). These are holomorphic coordinates on the
uniformizing double cover. Appendix~\ref{app:quartic} verifies this description in the
projective model at \(s_0\). The symmetry gives the chart at \(s_\infty\).

\subsection{Radii and normal framings}
On the \(H_0,H_1\) faces let \(E\) be the normal radius at which
the two collars are joined.
Write \(E=e^{-L}\), so that increasing \(L\) brings these circles
closer to the deleted lines. Around each gluing circle keep an open
annulus of half-width \(h\) in the logarithm of the radius. We take
\(h/L\) to be a small fixed fraction and then take \(L\) large with
the original tubes fixed. Appendix~\ref{app:choices} gives the
normalizations of \cite{archive} used throughout. With narrow collars
there is room between each gluing annulus and the fixed part of \(U\)
to interpolate the area forms.

Let \(\rho\) be a smooth function, zero for \(x\le0\) and equal to
\(x\) for large \(x\). For \(i=0,\infty\) put
\[
 P_i(w)=\tfrac14\{\rho(-\log|z_1(w)|)-\rho(-\log|z_i(w)|)\}.
\]
At a pole use \(\rho(-\infty)=0\). The horizontal framings use a
nonvanishing function \(\kappa:\pants\to\C^*\) equal to
\(1,-w,-z_1(w)\) near \(0,\infty,1\), respectively, and an odd
nonincreasing smooth function \(\nu\) equal to zero near the origin
and to \(-\pi/2\) for large positive arguments. Appendix~\ref{app:choices}
specifies the three functions between these regions.

Use \((n,w)\) for the \emph{marked} coordinates of a face. Its chart
\(\widehat\Psi_D(n,w)=\Psi_D(p,w_{\rm raw})\) is defined on the inverse
image of the domain of \(\Psi_D\) under the following change of variables.
\begin{equation}\label{eq:mark}
\begin{array}{c|ll}
 D & p&w_{\rm raw}\\ \hline
 V_0,V_2,V_3& e^{-L/2-P_0(w)}n & w\\
 V_1& e^{-L/2-P_\infty(w)}n & w\\
 H_0,H_1& En & w\\
 H_2 & E^3 n/\kappa(w)&w\\
 H_3 & E\,n\kappa(1/w)e^{-i\nu(s)/2}& w e^{-i\nu(s)},\quad s=\log|w|.
\end{array}
\end{equation}
The base change on \(H_3\) preserves orientation and is independent of
the normal coordinate. In every chart \(|n|=1\) is the middle of the
gluing collar \(|\log|n||<h\).

\subsection{The attaching maps}\label{sub:walls}
The pairings of Figure~\ref{fig:pairings} have the following expressions in the marked coordinates.
The middle column gives the relation of the two copy labels. A face
paired with itself on the opposite copy will be called a fold.
\begin{equation}\label{eq:walls}
\begin{array}{c|c|c}
 \text{source and target}&\text{copy}&(n',w')\\ \hline
 V_1\longrightarrow V_0 &\text{same}&(-1/n,\,1-1/w)\\
 H_0\longrightarrow H_1 &\text{opposite}&(-1/\bar n,\,\bar w)\\
 V_2\longrightarrow V_2,\ V_3\longrightarrow V_3
          &\text{opposite}&(-1/\bar n,\,1-\bar w)\\
 H_3\longrightarrow H_3 &\text{opposite}&(1/\bar n,\,1/\bar w).
\end{array}
\end{equation}

The fold on \(H_2\) includes a twist in the angular direction. Write
\(w=e^{s+i\theta}\). Choose a smooth nondecreasing function \(\tau\)
which increases by one as \(\theta\) increases by \(2\pi\). On
\([0,2\pi]\) it rises from zero to one in an interval contained in
\((1,\pi)\). For the phase of the normal coordinate use a smooth
nondecreasing function \(\alpha\) with \(\alpha(0)=0\) and
\(\alpha(x+1/2)=\alpha(x)+1/2\). It is constant in a fixed
neighborhood of each half-integer whose radius exceeds \(h/L\).
We use the functions in Appendix~\ref{app:choices} and the linear
coordinate \(s/L\) in the radial direction.
For any integer \(j\) for which both chart representatives belong to
the retained collars, put
\begin{equation}\label{eq:fold}
 b=-s/L-\tau(\theta),\qquad s'=L(b+j),\qquad
 w'=e^{s'+i\theta},\qquad
 n'=\frac{(-1)^j}{\bar n}
               \exp\{-\pi i[\alpha(b)-\alpha(s/L)]\}.
\end{equation}
Identify these representatives on opposite copies. The multiple \(jL\)
accounts for the period produced by the first row of \eqref{eq:walls}.
In fact that row acts in the adjacent \(H_2\) coordinates as
\((n,s,\theta)\mapsto(-n,s-L,\theta)\), by
\eqref{eq:corners} and~\eqref{eq:mark}. In the coordinate
\(u=n\exp(\pi i\alpha(s/L))\), which is unchanged by this period, the
fold acts as
\begin{equation}\label{eq:flatfold}
        (u,s,\theta)\longmapsto
        (1/\bar u,\,-s-L\tau(\theta),\,\theta).
\end{equation}
The last two coordinates are taken modulo \(L\) and \(2\pi\),
respectively. The seam formed by \(V_1\sim V_0\) is \(s/L=1/2\bmod 1\).
Its image has \(s'/L=1/2-\tau(\theta)\bmod 1\), so the two seams
coincide at precisely those angles for which \(\tau(\theta)\) is an
integer.

The fixed base curve in \eqref{eq:flatfold} satisfies
\(2s/L+\tau(\theta)=0\bmod 1\), giving the winding numbers of
Section~\ref{sec:glue}. To continue at its puncture, lift \(s+i\theta\)
near zero and put \(q_1=z_1(e^{s+i\theta})\). In the opposite \(H_3\)
chart \(n_3=\bar u\) and \(w_3=(2\bar q_1-E^2)/(2\bar q_1+E^2)\).
Thus the missing base point \(q_1=0\) is the regular point \(w_3=-1\).

\subsection{Coordinates on the torus neighborhoods}\label{sub:capcoords}
For each of the three regions at an attachment in Section~\ref{sub:caps},
the following table gives the coordinates \(k=(k_1,k_2)\) of the new
chart in terms of the original coordinates \((p,w)\) on \(D\) near
its intersection with \(D'\). The copy column compares the sign on
\(U\) with that of the new chart.

The scale in the table can be read off at \(V_3\cap V_1\). Put
\(a=\log|p|\) and \(b=\log|z_1(w)|\). By \eqref{eq:corners} and
\eqref{eq:mark} the middle radii on the two faces coincide where
\[
             L/2+a-b/4=0,\qquad L/2+a-(2a-b)/4=0 .
\]
Thus \(a=b=-2L/3\). Dividing \(p\) and \(z_1(w)\) by their common
modulus \(\delta=E^{2/3}\) brings this torus to
\(|k_1|=|k_2|=1\).
\begin{equation}\label{eq:sectors}
\begin{array}{cc|cc|l}
 D&D'&\text{cap}&\text{copy}&\delta(k_1,k_2)\\ \hline
 V_3&V_1&\mathrm I&\text{same}&(p,z_1(w))\\
 V_0&H_1&\mathrm I&\text{same}&(-E/p,E^2/(p^2z_0(w)))\\
 V_3&H_0&\mathrm I&\text{opposite}&(-E/\bar p,-\overline{z_0(w)})\\
 V_0&V_2&\mathrm {II}&\text{same}&(p,z_1(w))\\
 V_2&H_3&\mathrm {II}&\text{opposite}&
   (-E/\bar p,-E^2/(\bar p^2\overline{z_0(w)}))\\
 V_1&H_3&\mathrm {II}&\text{same}&(-E/p,-z_\infty(w)).
\end{array}
\end{equation}

Write \(r(k)=\max_i|\log|k_i||\). Let \(R_{\rm in}<R_{\rm out}\)
be the half-widths of the two concentric squares in
Figure~\ref{fig:torus}. They are fixed multiples of \(h\), small in
proportion to \(L\), as specified in Appendix~\ref{app:choices}.
Each new chart is \(r(k)<R_{\rm out}\). In each copy of \(U\) retain
\(\log|n|>-h\) at every face and \(r(k)>R_{\rm in}\) wherever
\eqref{eq:sectors} applies. Glue the two retained pieces by
\eqref{eq:walls} and \eqref{eq:fold} on \(|\log|n||<h\), whenever
both representatives are retained. Attach the four torus neighborhoods
by \eqref{eq:sectors} on \(R_{\rm in}<r(k)<R_{\rm out}\).
This is the collar description of the smooth gluing in
Section~\ref{sec:glue}.

\section{Forms on the necks}\label{sec:necks}
We use the complex orientation on both copies of \(U\). Conjugating both
complex coordinates preserves this orientation. A form on a positive
piece will be assigned its negative on the corresponding negative
piece. The sign of a face map will mean \(+1\) if it preserves the copy
label and \(-1\) if it exchanges the labels.

\subsection{Normal radii and the location of the gluing}
Near each crossing let \(r_D\) denote the modulus of the axis coordinate
normal to \(D\), on the uniformizing cover at a double point. Thus
\(r_D=|p|\) in the unmarked charts at ordinary crossings, except for a
horizontal face at \(\infty\), where \(r_D=|p|/|z|\). At either double
point \(r_D=|p|/\sqrt{|z|}\). Over the intervening compact part of
each punctured line extend \(r_D\) as \(|p|\) times a positive smooth
function of its base. These choices are independent of \(L\). On a
sufficiently small neighborhood of the crossing of \(D,D'\), put
\(x=r_D,\ y=r_{D'}\).

\begin{lemma}\label{lem:location}
As \(L\) tends to infinity with the unmarked charts fixed, the retained
gluing collar of \(D\) lies in an arbitrarily small normal neighborhood
of \(D\). Each cap attachment lies in an arbitrarily small neighborhood
of its crossing. Consequently, over a fixed compact subset of a
punctured line there is room, between a fixed small normal circle and
its gluing collar, for a band disjoint from every other identification.
\end{lemma}
\begin{proof}
Let \(N_D=\log|n|\) in the marked chart. At its three punctures write
\[
        N_D=d_D L+\log x+m_D\log y+O(1).
\]
The coefficients obtained from \eqref{eq:corners} and \eqref{eq:mark}
are as follows. The bounded terms are independent of \(L\).
\begin{equation}\label{eq:weights}
\begin{array}{c|c|ccc}
  &d_D&m_D(0)&m_D(\infty)&m_D(1)\\ \hline
 V_0,V_2,V_3&1/2&1/4&0&1/2\\
 V_1&1/2&0&1/4&1/2\\
 H_0,H_1&1&0&1&0\\
 H_2&3&0&0&1\\
 H_3&1&1&1&-1
\end{array}
\end{equation}
For example, at a vertical--vertical crossing \(|p|=xy\) and
\(|z|=y^2\). The factor \(P_i\) in the marked log radius contributes
\(-\tfrac12\log y\). At \(H_2(\infty)\) one has \(|p|=xy\) and
\(|\kappa(w)|=1/y\), so \(N_{H_2}=3L+\log x\).

On a compact part of a punctured line, \(N_D=d_DL+\log r_D+O(1)\).
In a crossing box where both charts apply, the adjacent marked radius
satisfies \(N_{D'}\ge-h\) on the retained piece. If \(m_D>0\), substitution
of this lower bound gives
\[
 (1-m_Dm_{D'})\log x
 \le N_D-(d_D-m_Dd_{D'})L+m_Dh+O(1).
\]
At every incidence, \(d_D-m_Dd_{D'}\ge1/4\),
\(|m_D|\le1\), and \(1-m_Dm_{D'}>0\). On \(|N_D|<h\) the right
side is at most \(-L/4+2h+O(1)\). The fixed ratio \(2h/L\) is less
than \(1/4\), so \(x\) tends to zero uniformly. For \(m_D\le0\) this follows
directly from \(N_D=d_DL+\log x+m_D\log y+O(1)\) and the upper bound
on \(y\). To apply these estimates it suffices to take smaller boxes
at the crossings. The two charts are both defined when both axes are
small. If \(y\) stays bounded below, the compact-base estimate applies.
If \(y\to0\) while \(x\) stays bounded below in a crossing chart, the
\(D'\) chart is defined over a compact part of its base for all
sufficiently small \(y\), and the same inequality applies.

Write \(R=R_{\rm out}\). In the first and fourth rows of
\eqref{eq:sectors} both \(\log|p|\) and \(\log|z|\) are within \(R\)
of \(-2L/3\). The underlying axis radii are \(\sqrt{|z|}\) and
\(|p|/\sqrt{|z|}\), whose logs are at most \(-L/3+3R/2\). In the
other rows the axis radii are \(|p|\) and \(|z|\), with logs at most
\(-L/3+R\) and \(-2L/3+3R\), respectively. Thus both radii tend to
zero whenever the fixed ratio \(R/L\) is less than \(2/9\), as it is
for the squares in Appendix~\ref{app:choices}. A sufficiently thin
tube over a compact subset of a punctured line is separated from all
the other lines. The last
assertion follows.
\end{proof}

Fix a small \(\epsilon>0\) independent of \(L\). Around \(\cD\) use the
plumbing of the tubes \(r_D<3\epsilon\), rounded slightly where two
boundary faces meet. Its complement is a compact core \(C\) with
boundary \(M\). Choose the rounding and a collar of \(M\) where
all the applicable radii exceed \(2\epsilon\). We take \(\epsilon\) small
enough that every overlap of tubes of radius \(4\epsilon\) is in a
crossing box for \eqref{eq:corners}. By Lemma~\ref{lem:location}, \(Y\)
contains two embedded copies of \(C\) for large \(L\). We first construct
a form \(\eta\) on their exterior, including a collar on each core side.

\subsection{Logarithmic forms at the crossings}
Use \((p,w_{\rm raw})\) on the four vertical faces and on \(H_0,H_1\),
and the marked coordinates \((n,w)\) on \(H_2,H_3\). Write \(\phi\)
for the argument of the normal coordinate. Set \(X=\log|p|+L/2\)
on the vertical faces, \(X=\log|p|+L\) on \(H_0,H_1\), and
\(X=\log|n|\) on \(H_2,H_3\).
On an ordinary wall of sheet sign \(\varepsilon\),
\(X'=-X\) and \(\dd\phi'=-\varepsilon\,\dd\phi\).
Indeed, the three puncture coordinates are permuted up to signs and
conjugation, giving
\(P_\infty(w)+P_0(1-1/w)=0\) and \(P_0(w)+P_0(1-\bar w)=0\).
In \eqref{eq:mark} the normal maps on the vertical faces consequently
reduce to \(-E/p\) and \(-E/\bar p\), respectively. On \(H_0\)
the normal map is \(-E^2/\bar p\).

At a puncture with complex coordinate \(z\), put \(k=\log|z|\)
and \(\psi=\Arg z\). A positive definite symmetric matrix \(G\) gives
the logarithmic Kähler form
\begin{equation}\label{eq:log}
 \eta_G=\sum_{i,j=1}^2G_{ij}\,\dd x_i\wedge\dd\theta_j,\qquad
 (x_1,x_2)=(X,k),\quad(\theta_1,\theta_2)=(\phi,\psi).
\end{equation}
A monomial substitution of exponent matrix \(A\) pulls \(G\) back
to \(A^tGA\). Simultaneous conjugation changes the sign of the form.
We need the coefficient \(\lambda=G_{11}\) to be constant along
each face, since it gives the area density on the normal annuli.
Write \(G=\mat{\lambda}{b}{b}{d}\).

Here is one choice and its derivation. Set \(\lambda=4\) on the
vertical faces, \(\lambda=2\) on \(H_0,H_1\), and \(\lambda=1\)
on \(H_2,H_3\). Prescribe \(b=0\) on every horizontal face at
\(0,\infty\), and also on \(H_2,H_3\) at \(1\).
At an end of a horizontal face \(H\), passage to the raw chart
has exponent matrix \(J_{H,i}=\mat1{j_{H,i}}01\).
In the order \(0,\infty,1\), the exponents from \eqref{eq:mark}
are \((0,1,-1)\) for \(H_2\), \((-1,0,1)\) for \(H_3\), and
\((0,0,0)\) for \(H_0,H_1\).
Thus, at a vertical--horizontal crossing, the first row of
\eqref{eq:corners}, followed by \(J_{H,i}^{-1}\), has exponent
matrix \(\mat q110\), where
\[
 q=-j_{H,0}\quad\hbox{at }V(\infty)\longrightarrow H(0),
 \qquad
 q=1-j_{H,\infty}\quad\hbox{at }V(0)\longrightarrow H(\infty).
\]
Pulling back the diagonal matrix on \(H\) gives
\[
 d_H=4-q^2\lambda_H,\qquad b_V=q\lambda_H,\qquad d_V=\lambda_H.
\]
At the two horizontal--horizontal crossings, directed from \(H_0,H_1\)
to \(H_2,H_3\), respectively, the same matrix occurs with
\(q=-j_{H,1}=1,-1\). Since the source coefficient is \(2\) and the
target coefficient is \(1\), the target matrix is the identity.
The source has \(b=q\) and \(d=1\).

Across an ordinary wall the base coordinate changes to a constant
unit times \(z\) or \(\bar z\). After accounting for the sheet sign,
the matching equation is congruence by \(S_0=\operatorname{diag}(-1,1)\),
which reverses \(b\) and preserves \(d\). On \(V_1\to V_0\) the
puncture permutation is \(0\mapsto\infty\mapsto1\mapsto0\).
On the self-paired \(V_2,V_3\) it interchanges \(0\) and \(1\).
These identifications supply the remaining vertical entries at \(1\).
For reference, the entries \((b,d)\) obtained in this way are
\begin{equation}\label{eq:gram}
\begin{array}{c|r|ccc@{\qquad}c|r|ccc}
 &\lambda&0&\infty&1&&\lambda&0&\infty&1\\ \hline
 V_0&4&(2,2)&(0,1)&(-1,1)&H_0&2&(0,4)&(0,2)&(1,1)\\
 V_1&4&(0,1)&(1,1)&(-2,2)&H_1&2&(0,4)&(0,2)&(-1,1)\\
 V_2&4&(1,1)&(0,2)&(-1,1)&H_2&1&(0,4)&(0,4)&(0,1)\\
 V_3&4&(2,2)&(0,2)&(-2,2)&H_3&1&(0,3)&(0,3)&(0,1).
\end{array}
\end{equation}
Every determinant is positive. The ordinary horizontal walls respect
the table, since \(H_0\to H_1\) fixes each puncture and the fold
on \(H_3\) interchanges \(0,\infty\). At the index-two crossings
\(V_0(1)\leftrightarrow V_2(1)\) and
\(V_1(1)\leftrightarrow V_3(1)\), the two end matrices agree.
They have \(b=-d\), exactly the condition for invariance under
the exponent matrix \(\mat102{-1}\) in \eqref{eq:corners}.

It remains to check the four torus neighborhoods. In the coordinates
\((k_1,k_2)\) of \eqref{eq:sectors} use the matrix at \(V_3(1)\)
for type I and the matrix at \(V_0(1)\) for type II. In each group
of three sectors the exponent matrices, with conjugation recorded
by the sheet sign, are \(I,\mat{-1}0{-2}{-1},S_0\). For a cap
matrix \(\mat4{-d}{-d}d\), the last two substitutions both give
\(\mat4ddd\). With \(d=2\) and \(d=1\) these are exactly the entries
for the two remaining sectors of each type. Since \(k_1,k_2\) are
nonzero throughout the chart, the logarithmic form is smooth across
the central torus \(|k_1|=|k_2|=1\).

\subsection{Forms over the punctured lines}
On a positive face choose a function \(l\), a one-form \(a\), and a
positive two-form \(\gamma\) on its base \(\pants\). Prescribe at each
puncture
\[
       l=bk,\qquad a=(b/\lambda)\dd\psi,\qquad
       \gamma=(d-b^2/\lambda)\,\dd k\wedge\dd\psi ,
\]
using \eqref{eq:gram}. Define the moment coordinate \(\mu=\lambda X+l\),
and put
\begin{equation}\label{eq:annulus}
 \eta=\dd\{\mu(\dd\phi+a)\}+\gamma,\qquad
 \tfrac12\eta^2=\lambda\,\dd X\wedge(\dd\phi+a)
                                  \wedge(\gamma+\mu\,\dd a).
\end{equation}
The first formula agrees with \eqref{eq:log} at each end. The support
of \(\dd a\) is compact on the base, and the retained interval of \(X\)
over that support is bounded for fixed \(L\). Increase \(\gamma\) there
until \(\gamma+\mu\,\dd a\) is positive at every normal radius.
In particular the restriction to each normal annulus is
\(\lambda\,\dd X\wedge\dd\phi\).

For a base map \(g\) from one ordinary face to another, use
\[
       g^*l'=-l,\qquad g^*a'=-\varepsilon a,\qquad
       g^*\gamma'=\varepsilon\gamma.
\]
The prescribed values satisfy these identities at the punctures.
On two distinct faces one transports the data from the first to the
second. On a self-paired face one averages each extension under the
indicated signed pullback, then increases the base area by an
invariant positive density as needed. On \(H_3\) one can take \(l=a=0\).
Use \(-\eta\) on the negative copies. The signed forms now agree under
the ordinary identifications.

\subsection{The shear on the periodic face}\label{sub:shear}
On \(H_2\) take \(l=a=0\), \(N=\log|n|\), \(\phi=\Arg n\). Away from a
small disk about \(w=1\) take \(\gamma=4\,\dd s\wedge\dd\theta\), in
accordance with both infinite cylindrical ends of its base. In a smaller
punctured disk use \(\dd\log|z_1|\wedge\dd\Arg z_1\), as required by
\eqref{eq:gram}. Interpolate the two positive area forms by a cutoff
depending on \(|s+i\theta|\) on the disk, lifting \(\theta\) near zero.
Both forms there change sign under \((s,\theta)\mapsto(-s,\theta)\)
since \(z_1(1/\bar w)=-\overline{z_1(w)}\). On \(|s|<L/2+h\) the
two ends agree under the period, so \(\gamma\) gives a form on the
base torus punctured at \((s,\theta)=(0,0)\). The sheared reflection
\(R(s,\theta)=(-s-L\tau(\theta),\theta)\)
satisfies \(R^*\gamma=-\gamma\). Indeed \(R\) preserves the disk,
acts there by the ordinary reflection, and has determinant \(-1\)
elsewhere.

Define a one-form \(a_L\) on the base cylinder by
\(\pi\,\dd(\alpha(s/L))\) for \(|s|\le L/2\), continued by zero outside
that interval. It vanishes near the endpoints. Take a smooth cutoff
\(\lambda_0(N)\) equal to one on \(|N|\le h\) and zero on \(|N|\ge2h\).
On the positive piece add to \(\dd N\wedge\dd\phi+\gamma\) the form
\begin{equation}\label{eq:shearcorrect}
                   \dd\{N\lambda_0(N)a_L\}.
\end{equation}
Since \(\dd a_L=0\), the correction is a multiple of \(\dd N\wedge a_L\).
The square of the resulting form is
\(2\,\dd N\wedge\dd\phi\wedge\gamma>0\). Its normal-annulus area is
unchanged.

Where \(a_L\ne0\), the ratio \(|s|/L\) stays in a fixed compact
subinterval of \((0,1/2)\), at distance greater than \(h/L\) from
both ends. This follows from the intervals on which \(\alpha\) is
constant. For \(|N|\le2h\) the unmarked tube size
in \eqref{eq:tubedomains} on \(H_2\) is
\(e^{N-3L}\max(1,|w|)/|\kappa(w)|\), less than \(r_0\) on those two
bands. The adjacent vertical marked radii in logarithmic units are
\(L/2+s\) at the small-\(w\) end and \(L/2-s\) at the large-\(w\) end.
These follow from \eqref{eq:corners} and the two vertical profiles at
the punctures facing \(H_2\). They exceed \(h\) on the support of
\eqref{eq:shearcorrect}. The remaining neighbor is \(H_0\) at \(w=1\).
There is no cap incident to \(H_2\). Hence \eqref{eq:shearcorrect}
extends by zero as a smooth correction in each middle piece and
preserves every ordinary wall identification, including the vertical
period.

In the \(H_2\) gluing collar the vertical truncations give
\(|s|<L/2+h\). In the two margins beyond \(|s|=L/2\) the periodic
differential \(\dd(\alpha(s/L))\) vanishes, so \(a_L\) agrees with it
times \(\pi\) throughout the collar. The corrected form there is
\[
          \dd N\wedge\dd\Arg u+\gamma,\qquad
                    u=n e^{\pi i\alpha(s/L)}.
\]
It changes sign under \eqref{eq:flatfold}, also for points carried by
the shear from a corner to the middle of the cylindrical base.
Near \(w=1\) both \(\tau\) and \(a_L\) vanish in the chosen lifts,
and the fold is the ordinary conjugate inversion on each coordinate.
This finishes the construction of the closed symplectic form \(\eta\)
on the exterior of the two cores.

\section{The form on the complex pieces}\label{sec:cores}
Choose one point on each punctured line, compatibly with the face maps.
For definiteness take \(w=i,1+i\) on \(V_1,V_0\), respectively, and
\(i,-i\) on \(H_0,H_1\). On \(V_2,V_3\) take \(w=1/2\).
On \(H_2,H_3\) take \(w=e^{i}\). The last four points are fixed by
their respective base maps. In particular, near the chosen point on
\(H_2\), \(\tau=0\) and the base map in \((s,\theta)\) is
\((-s,\theta)\). All eight points and their small base disks can be
chosen independently of \(L\).

\begin{lemma}\label{lem:hyperplane}
There is an orbifold symplectic form \(\omega_S\) on \(S\) giving
area one to each of the eight lines. In the holomorphic axis
coordinates at a crossing it is a product form in a neighborhood of
the origin. One can choose \(\omega_S\) together with an embedded
symplectic genus-one surface \(A_0\) of square four such that, near
\(\cD\), \(A_0\) consists of the eight normal fibers over the points
specified above.
\end{lemma}
\begin{proof}
Give the hyperplane class on \(S\) the Fubini--Study representative,
normalized to have integral one on a projective line. It is positive
away from the two ordinary double points. On a uniformizing ball at each
of them add a small positive multiple of \(\dd\dd^c\) of a cutoff times
\(|x|^2+|y|^2\), using a cutoff equal to one near the origin. The
orbifold pullback is then positive definite at the origin and on the
inner ball. On the compact cutoff annulus positivity persists for small
coefficient. This exact change preserves the class.

To make the form a product at a crossing, write a local Kähler
potential \(\varphi\) in the specified axis coordinates. Subtract its
constant, linear and pluriharmonic quadratic terms and replace it
near zero by a positive diagonal quadratic \(Q\). Interpolate by
\(\chi Q+(1-\chi)\varphi\), with the cutoff varying on a long interval
of \(\log r\), \(r=(|x|^2+|y|^2)^{1/2}\). Indeed
\(Q-\varphi=O(r^2)\) and \(\dd(Q-\varphi)=O(r)\). The error in the
complex Hessian, in addition to the convex combination of the two
Hessians, is bounded by a constant times
\(\sup|r\chi'|+\sup|r^2\chi''|\). It can be made smaller than their
common positive lower bound. At a quotient point take invariant
potentials.

By Section~\ref{sec:pencil} a general hyperplane section is a
smooth elliptic curve of square four. It avoids the nodes and the
crossings and meets each of the eight lines transversely once.
Choose the preceding local changes disjoint from this section.
Move its eight intersection points to the prescribed points by
isotopies supported along paths in the punctured lines. Extend these
to ambient isotopies preserving the divisor, with support away from
the crossings. The tubular projections in \eqref{eq:twocharts}
extend across each such compact base disk. For example \(t=p\) on
\(V_0\), with \(v/p=w/(w-1)\) on the exceptional line, and the normal
derivative of \(v-1\) on \(H_0\) is \(-w\). The other charts follow
by symmetry. The transverse surface disk is a graph over the normal
disk in these coordinates. Subtract its base displacement to
straighten it, extending the isotopy on a smaller disk to the ambient
manifold. Carry the symplectic form by the same diffeomorphism.
Each line stays symplectic and the corner models are preserved.
By compactness we may take the radius \(4\epsilon\) of
Section~\ref{sec:necks} small enough that these eight fibers are
the entire intersection of \(A_0\) with the plumbing.
\end{proof}

\subsection{Collapse in the normal directions}
In the tube of a line \(D\), contract each normal disk radially by
\(r e^{i\varphi}\mapsto f(r)e^{i\varphi}\), where \(r=r_D\),
\[
  f(r)=0\quad(r\le\epsilon),\qquad f(r)=r\quad(r\ge2\epsilon),
       \qquad f'(r)>0\quad(r>\epsilon).
\]
For example one can take \(f(r)=rH((r-\epsilon)/\epsilon)\). In a
crossing box the two operations act separately on the two coordinates
and commute. At an index-two point they commute with simultaneous sign
change. Extending by the identity off the tubes gives a smooth
orbifold map \(c:S\to S\), homotopic to the identity through maps
preserving each component of \(\cD\).

The closed form \(c^*\omega_S\) is symplectic where \(c\) is a local
diffeomorphism. Where the normal coordinate to \(D\) has collapsed it
is the pullback of
\(\beta_D=(c|_D)^*(\omega_S|_D)\) by the tubular projection.
This is a nonnegative area density of integral one since \(c|_D\)
has degree one. It has compact support on the punctured line because
the neighboring normal coordinate also collapses near every puncture.
On a crossing box \(c^*\omega_S\) is the sum of two nonnegative radial
multiples of the ordinary area forms on the axes. It vanishes where
both axes have collapsed.

\subsection{Matching the base areas}\label{sub:base}
Let \(b_D\) be a nonnegative smooth two-form of integral one supported
in a small disk at the chosen point of \(D\). Choose the disks and
forms so that \(g^*b_{D'}=\varepsilon b_D\) across each face map \(g\)
of sign \(\varepsilon\). This is accomplished by transport on a pair
of distinct faces and by averaging with the signed pullback on a
self-paired face. On \(H_2\) the disk sits in the region
\(|s|<1\), \(\theta\) near \(1\), where \(R(s,\theta)=(-s,\theta)\).
Its copies under the vertical period are disjoint. Use the working
base coordinates on each face, incorporating the reparametrization
of \(H_3\) in \eqref{eq:mark}.

The difference \(b_D-\beta_D\) has integral zero and compact support.
Integration identifies \(H_c^2(\pants;\R)\) with \(\R\), so there is a
compactly supported one-form \(\xi_D\) on the base with
\(\dd\xi_D=b_D-\beta_D\). Fix a compact subset of each punctured line
containing the supports of these three forms in its interior.
Over these compact sets the moment coordinate \(\mu\) in
\eqref{eq:annulus} satisfies
\begin{equation}\label{eq:shift}
       \mu/\lambda-d_D L=\log r_D+g_D(w)
\end{equation}
for a bounded smooth function \(g_D\) independent of \(L\).
Indeed the working normal coordinate differs from the unmarked
one by a scale \(E,E^3\) and a base factor on the two marked
horizontal faces, and \(l\) can be fixed independently of \(L\).
This proves \eqref{eq:shift} directly from \eqref{eq:mark}.

Choose a smooth decreasing cutoff \(\zeta=\zeta_D(\mu)\) between zero
and one, zero on the core side and one on the gluing side. Arrange
its transition where \(\mu/\lambda-d_D L\in[-D_0-1,-D_0]\).
Here \(D_0>0\) is a fixed constant chosen so large that on the compact
base supports \(r_D<\epsilon\) throughout the transition and the
correction cylinders for different lines are disjoint. This is possible
by \eqref{eq:shift}, since the supports avoid crossings. After \(D_0\)
is fixed take \(L\) sufficiently large. The transition bands are fixed
compact subsets of \(U\) in unmarked coordinates. By
Lemma~\ref{lem:location} they lie between the core and every
applicable gluing collar.

Add \(\dd(\zeta(\mu)\xi_D)\) to \(c^*\omega_S\) on the tube over the
support of \(\xi_D\), suppressing pullbacks from the base. It extends
by zero as a correction on the rest of the unglued piece. In the
transition band the new form is
\begin{equation}\label{eq:omega0}
 \Omega=(1-\zeta)\beta_D+\zeta b_D+
              \zeta'(\mu)\,\dd\mu\wedge\xi_D .
\end{equation}
Deeper in that cylinder it is \(b_D\). Near every gluing collar the
form is the matched base form, possibly zero. Indeed the portion of
the original or transported base area that can be nonzero lies over
the fixed compact supports on the corresponding face. Its thin normal
cylinder avoids other collars by Lemma~\ref{lem:location}. Where
both coordinates collapse away from these supports the form is zero.
This also puts the four cap attachments in its zero set. Use the
negative form on the opposite copy and extend over each cap by zero.
The result is a global closed two-form \(\Omega\) with
\(\sigma^*\Omega=-\Omega\).

Put \(b_\zeta=(1-\zeta)\beta_D+\zeta b_D\). In the transition band the
neck form is \(\dd\mu\wedge(\dd\phi+a)+\gamma+\mu\,\dd a\), so
\begin{equation}\label{eq:wedge}
       \Omega^2=0,\qquad
       \eta\wedge\Omega=\dd\mu\wedge\dd\phi\wedge b_\zeta\ \ge0 .
\end{equation}
Each term containing \(\zeta'\) repeats \(\dd\mu\) or contains three
base differentials. The sign in \eqref{eq:wedge} follows from
\(\partial_X\mu=\lambda>0\). On a deeper face the same inequality
follows by restricting \(\eta\) to the normal annuli. In the product
crossing boxes, before the area transport, the logarithmic form is
Kähler and \(c^*\omega_S\) is semipositive for the same complex
structure. On the support of the shear correction
\eqref{eq:shearcorrect}, \(|s|/L\) is bounded away from zero and
\(|N|\le2h\). There the
two axis radii are \(e^{-|s|}\) and \(e^{N-3L}\), by
\eqref{eq:corners} and \eqref{eq:mark}. For large \(L\) both have
collapsed and \(\Omega=0\). The two sheet signs cancel in every
wedge product.

\section{The periods on the core boundary}\label{sec:periods}
The form \(\eta\) is symplectic up to a collar of \(M=\partial C\).
We shall adjust its cohomology class there by adding area over the
eight face disks. There are six independent choices of coefficient,
one for each orbit of the face names in \eqref{eq:walls} and
\eqref{eq:fold}.

Let \(P_Z\subset Z\) be the resolved plumbing on the other side of
\(M\). Its divisor has ten components, the eight proper transforms
and the two curves \(C_0,C_\infty\). The resolution inserts a
\((-2)\)-sphere at each index-two crossing and is an isomorphism
near \(M\). Thus this is the usual plumbing of the ten disk
bundles. Write \(l_0\) for the line class of the plane, \(e_j\) for
the exceptional class over \(p_j\), and \(e_*\) for the
exceptional class over \(o\). The classes of the ten
curves in \(H_2(Z;\Z)\) are
\begin{equation}\label{eq:classes}
\begin{aligned}
 V_j&=e_j,\quad
 C_0=l_0-e_0-e_2-e_*,\quad C_\infty=l_0-e_1-e_3-e_* ,\\
 H_0&=l_0-e_2-e_3,\quad H_1=l_0-e_0-e_3,\quad
 H_2=l_0-e_0-e_1,\quad H_3=l_0-e_2-e_1 .
\end{aligned}
\end{equation}
They span the rank-six group \(H_2(Z;\Z)\). Their intersection
matrix \(G_P\) has rank six, since the intersection form of \(Z\)
is nonsingular.

\begin{lemma}\label{lem:periods}
By adding nonnegative multiples of the six signed base forms to
\(\eta\) one obtains a closed symplectic form on the exterior of the
cores whose restriction to either core boundary is exact.
\end{lemma}
\begin{proof}
Use real coefficients. Evaluation on the ten spheres identifies
\(H^2(P_Z)\) with \(\R^{10}\). By duality, the map
\(H^2(P_Z,M)\to H^2(P_Z)\) has matrix \(G_P\). Therefore the image of
\(H^2(P_Z)\to H^2(M)\) is \(\R^{10}/\operatorname{im}G_P\) and has
dimension four. A class of \(M\) lies in this image precisely when it
pairs trivially with \(\ker[H_2(M)\to H_2(P_Z)]\).

This kernel is generated by the angular tori at the crossings.
Indeed it is the boundary image of \(H_3(P_Z,M)=H^1(P_Z)\).
The latter is the first cohomology of the dual graph because each
component is a sphere. On \(M\), the transverse slice over the
midpoint of an edge is the two-torus of normal angles. Its dual is
the restriction of the edge cochain, as can be seen by projecting
the plumbing neck \(T^2\times[0,1]\) to the interval. Subdividing an
edge by a \((-2)\)-curve inserts an annular circle-bundle piece between
such tori. Our form has zero integral on each of them by
\eqref{eq:log}, since the log radii are constant there. Thus its
boundary class lies in the four-dimensional image.

Over a selected face orbit, pull \(b_D\) back by the normal projection
all the way from \(M\) to the gluing collar, with the sheet signs. Its
compact support on the base gives a closed form on the full neck
exterior, zero on the caps. On a single positive boundary this is the
restriction of a class on \(P_Z\) of degree one on each selected line,
zero on the other spheres. One obtains that extension simply by allowing
the entire normal disk over the support. The six such degree vectors
span the subspace \(V\subset\R^{10}\) defined by zero entries on
\(C_0,C_\infty\), equal entries on \(V_0,V_1\), and equal entries
on \(H_0,H_1\).

To compute \(V\cap\operatorname{im}G_P\), write \(d,p_0,p_1,p_2,p_3,p_*\)
for the evaluations of a class of \(Z\) on \(l_0,e_0,e_1,e_2,e_3,e_*\).
The vectors in \(\operatorname{im}G_P\) are exactly their evaluations
on the ten curves. In \eqref{eq:classes} the two equalities give
\(p_0=p_1\) and \(p_2=p_0\). The two zero entries give
\(p_0+p_2=p_1+p_3\) and determine \(p_*\).
Hence \(p_j=p\) for all \(j\) and \(p_*=d-2p\). Conversely any \(p,d\)
give an element of the intersection. It follows that \(V\) maps with
rank \(6-2=4\) onto the residual quotient. Taking \(p=1,d=3\) gives
the vector equal to one on each of the eight lines and zero on
\(C_0,C_\infty\).

Add a linear combination of the six base forms to cancel
\([\eta|_M]\). Adding a sufficiently large multiple of the last
kernel vector makes every coefficient nonnegative. The normal
annuli have positive area, so adding these nonnegative base forms
preserves the positive square on their supports. Their wedge with
the derivative term in \eqref{eq:omega0} vanishes by base dimension.
All the wedge estimates of Section~\ref{sec:cores} still hold. The
other boundary class vanishes by the sheet symmetry.
\end{proof}

\section{The closed symplectic form and its canonical class}
\label{sec:canonical}
Use the corrected form of Lemma~\ref{lem:periods} on a neighborhood
of the exterior of the cores. On a collar of \(M\) write it as
\(\dd\lambda_M\). Continue into the first core by
\(\dd(\chi_M\lambda_M)\), with \(\chi_M=1\) near \(M\) and
\(\chi_M=0\) before the collar ends. Use its signed image on the
other core. Denote the resulting smooth closed form by
\(\widetilde\eta\). The derivative of \(\chi_M\) is supported where
\(\Omega\) is symplectic.

\begin{proposition}\label{prop:omega}
For all sufficiently large \(t>0\),
\(\omega_t=\widetilde\eta+t\Omega\) is symplectic and
\(\sigma^*\omega_t=-\omega_t\).
\end{proposition}
\begin{proof}
On the area-transport bands, on the deeper annuli and on the caps,
\(\widetilde\eta^2>0,\ \Omega^2=0,\ 
\widetilde\eta\wedge\Omega\ge0\), by \eqref{eq:wedge} and the normal
area calculation. Before transport in a crossing box, both
\(\Omega^2\) and \(\widetilde\eta\wedge\Omega\) are nonnegative and
\(\widetilde\eta^2>0\). At any remaining point where the normal
collapse has rank two, the positive base form has the normal plane
as kernel. Thus \(\widetilde\eta\wedge\Omega>0\) there and on a
neighborhood. Rank zero in the original collapse occurs only in the
product boxes. These open regions cover the degeneracy set of
\(\Omega\), and \(\omega_t^2>0\) on them for \(t>0\). On their compact
complement \(\Omega^2\) is bounded below by a positive multiple of a
volume form. There \(t^2\Omega^2\) dominates the two lower terms of
\(\omega_t^2\) for large \(t\). Both summands are closed and change
sign under \(\sigma\).
\end{proof}

If \(v,w\) are tangent to \(\widetilde F\), then \(d\sigma\) fixes them
and \(\omega_t(v,w)=-\omega_t(v,w)\). Since \(\widetilde F\) has real
dimension two, it is Lagrangian.

\begin{proposition}\label{prop:canonical}
For sufficiently large \(t\) the canonical class \(K_{\omega_t}\) is
represented, under Poincaré duality, by a symplectic surface \(B\)
of genus nine and square eight.
\end{proposition}
\begin{proof}
Use the curve \(A_0\) of Lemma~\ref{lem:hyperplane} in both copies.
It meets the end over each of the eight chosen points in a normal
disk. The projections in \eqref{eq:mark} have the same normal
fibers as the original charts. Each of the base maps in
\eqref{eq:walls} and \eqref{eq:fold} takes the chosen center to the
corresponding center on its target. The two elliptic curves punctured
at their eight disks are therefore joined by eight annuli to a closed
embedded surface \(B\). The annuli over the opposite-sheet pairings
connect the two pieces, so \(B\) is connected.

On the normal fibers on the positive sheet \(\widetilde\eta\) has
area \(\lambda\,\dd X\wedge\dd\phi\) throughout the neck. The period
corrections are pulled back from the base. Before transport the
restriction of \(\Omega\) to the normal disk is the pullback of the
positive area of \(A_0\) by the nondecreasing radial contraction.
In the transport region \(\Omega\) restricts to zero there by
\eqref{eq:omega0}. On the compact remainder of the curve in the core,
\(\Omega\) restricts to positive area. Reversing the curve orientation
on the negative copy, we conclude that \(\omega_t|_B\) is an area
form after increasing \(t\) if necessary.

We have \(\chi(B)=2(0-8)=-16\). To compute \(B^2\), displace each
chosen base point infinitesimally. Choose the displacements compatibly
on paired faces, and tangent to the fixed base arcs on self-paired
faces. Each gives a nowhere-zero section of the normal bundle along
the corresponding annulus. The induced map on the transverse plane
is the derivative of the base map, independent of the normal angle
of the face. The section is therefore constant in the base framing
around each boundary circle and extends over the removed disk
without a zero. The relative normal Euler numbers of the two
punctured surfaces are their original self-intersections, four on
each. Reversing both the curve and its normal orientation preserves
this number. Thus \(B^2=8\).

Splitting \(TY|_B\) into its symplectic tangent and normal planes gives
\[
     c_1(Y,\omega_t)[B]=\chi(B)+B^2=-16+8=-8.
\]
By Proposition~\ref{prop:top}, \(b^+(Y)=1\) and
\(c_1^2=2\chi(Y)+3\sign(Y)=8\). Therefore
\(c_1(Y,\omega_t)+\PD[B]\) is orthogonal to \(\PD[B]\) and has
square zero. The orthogonal complement of a positive vector is
negative definite, so \(c_1(Y,\omega_t)=-\PD[B]\) in real
cohomology. As \(H^2(Y;\Z)\) is torsion-free this is also an
integral equality.
\end{proof}

Taking \(\omega=\omega_t\) in the two propositions gives
\[
              c_1(Y,\omega)\cdot[\omega]=-\int_B\omega<0 ,
\]
and proves Theorem~\ref{thm:main}.

\section{Surgery on the fixed torus}\label{sec:surgery}
Write \(T=\widetilde F\) for the fixed torus in \(Y\) and \(F\) for its
image in \(Q=Y/\sigma\). Denote their exteriors by
\[
 C=Y\setminus\operatorname{int}\nu T,\qquad
 W=Q\setminus\operatorname{int}\nu F .
\]
For either exterior \(P\), write \(P(s)\) for the filling by
\(\TT^2\times D^2\) in which the primitive boundary class \(s\) bounds
a meridian disk. An automorphism of \(\TT^3\) preserving the meridian
up to sign extends over \(\TT^2\times D^2\). Thus the unoriented
slope specifies the smooth filling.

\subsection{The longitude and its framing}
The fixed torus is the circle in the \(u\)-coordinate over the
closed oval of \eqref{eq:flatfold}. Recall that the longitude
\(b\in H_1(\partial W;\Z)\) traverses this oval once at fixed
\(u\)-angle and fixed normal argument. Theorem~\ref{thm:meridian}
and the homology calculation in Proposition~\ref{prop:top} give,
in additive notation,
\[
          \pi_1(W)=\Z\langle\mu\rangle,\qquad b=4\mu\text{ in }\pi_1(W).
\]
The exterior cover \(C\to W\) corresponds to the subgroup of even
powers of \(\mu\). Let \(m\) be the meridian of \(T\) and \(\ell\) the
lift of \(b\) at constant normal angle. The local squaring map on
the normal disk gives
\begin{equation}\label{eq:peripheralsurgery}
 q_*m=2\mu,\qquad q_*\ell=b,\qquad
 \pi_1(C)=\Z\langle m\rangle,\qquad \ell=2m\text{ in }\pi_1(C).
\end{equation}

The product framing of this tube is the Lagrangian framing for
\(\omega\). Indeed, its two normal coordinates specify the height
\(N=\log|u|\) and a signed displacement of the oval in the base.
In the first face chart the form has the expression
\(dN\wedge d\arg u+\beta\), with \(\beta\) pulled back from the base,
by Section~\ref{sub:shear}. This splitting continues in the second
face chart, where the fiber coordinate is \(\bar u\), the base
coordinate depends only on the base, and the sheet sign reverses.
The area terms added in constructing \(\omega\) are base forms on
these collars. Over a displaced oval and at constant height the
form therefore restricts to zero. The parallel tori in the marked
tube are Lagrangian, as asserted. In particular \(\ell\) is the
Lagrangian push-off. By \eqref{eq:peripheralsurgery} the push-off
of the same circle with linking number zero is \(\ell-2m\).

\subsection{Equivariant fillings}
To keep the upstairs filling simply connected, its meridian
\(p m+q\ell\) must kill the generator of \(\pi_1(C)\).
By \eqref{eq:peripheralsurgery} this is the condition \(p+2q=\pm1\).
For the double cover to extend with a branched core downstairs, the
projected slope \(2p\mu+qb\) must be twice a primitive slope
of odd covering monodromy. Take \(q=-2n\) and \(p=4n-1\).
The downstairs slope is primitive since \(\gcd(n,4n-1)=1\).
For \(n\geq0\) this gives
\begin{align}
 s_n&=(4n-1)m-2n\ell, & N_n&=C(s_n),\label{eq:upfamily}\\
 t_n&=(4n-1)\mu-nb, & X_n&=W(t_n).\label{eq:downfamily}
\end{align}
In particular \(N_0=Y\) and \(X_0=Q\). At \(n=1\) the slope
downstairs is \(3\mu-b\), the one used to define the homotopy sphere
in the archive. For every \(n\), the downstairs slope represents
\(-\mu\) in \(\pi_1(W)\). Its monodromy in the double cover is odd,
and its double lifts to \(s_n\).

Here is an attaching map exhibiting the involution. Keep the
fiber circle of \(T\) fixed and on the remaining two circles use the
ordered longitude and meridian coordinates, each of period one.
The columns of the respective matrices are the new longitude and
meridian in old coordinates.
\begin{equation}\label{eq:equivariantmatrix}
 \widetilde A_n=
 \begin{pmatrix}-1&-2n\\2&4n-1\end{pmatrix},
 \qquad A_n=
 \begin{pmatrix}-1&-n\\4&4n-1\end{pmatrix}.
\end{equation}
Both determinants are one. With \(D=\operatorname{diag}(1,2)\)
we have \(D\widetilde A_n=A_nD\), so these boundary maps commute with
the product double cover. A half-turn of the new meridian gives a
half-turn of the old one. Consequently the deck transformation on \(C\)
extends over the new filling by \((p,z)\mapsto(p,-z)\), and \(N_n\)
is the double cover of \(X_n\) branched over its core torus. For
\(n=1\), subtracting the second column of \(A_1\) from its first gives
the archive matrix \(\left(\begin{smallmatrix}0&-1\\1&3\end{smallmatrix}\right)\).
This longitude change extends over the incoming solid torus times a circle.
Thus \(N_1\) is the manifold \(Y''\) obtained by lifting the prescribed branch surgery. Its filling slope is \(3m-2\ell\). Its meridional coefficient in the
Lagrangian framing is three. The Luttinger surgeries used below
have meridional coefficient one.

\begin{proposition}\label{prop:familytop}
Each \(X_n\) is a homotopy four-sphere. Each \(N_n\) is homeomorphic
to \(S^2\times S^2\).
\end{proposition}
\begin{proof}
By \eqref{eq:peripheralsurgery}, \(s_n\) maps to \(-m\) in \(\pi_1(C)\).
Filling kills the normal subgroup generated by the meridian, so
\(N_n\) and \(X_n\) are simply connected. The torus fillings preserve
Euler characteristic and signature by additivity along \(\TT^3\).
Thus \(\chi(X_n)=2\), and the simply connected homology sphere \(X_n\)
is a homotopy sphere. Likewise \(\chi(N_n)=4\), \(\sign(N_n)=0\).

Orient the branch torus in \(X_n\). Twice the integral dual of its
preimage is the pullback of its dual downstairs, by the normal Thom
class formula. The latter dual is zero, and \(H^2(N_n;\Z)\) is
torsion-free. The core in \(N_n\) therefore has vanishing dual.
On its exterior \(w_2(N_n)\) is pulled back from \(X_n\). The kernel
of restriction in degree two modulo two is generated by the core
dual, so \(N_n\) is spin. Its unimodular rank-two form is even and
indefinite, hence hyperbolic. The conclusion now follows from
Freedman's theorem as in Proposition~\ref{prop:top}.
\end{proof}

\section{Distinguishing the smooth structures}\label{sec:sw}
We use the ordinary Seiberg--Witten invariant in the small-perturbation
chamber. For an oriented manifold homeomorphic to \(S^2\times S^2\)
there are precisely two characteristic classes of square eight.
Indeed, in a hyperbolic basis they have the form \(2i e+2j f\) with
\(8ij=8\), and hence are opposite. Each determines a unique
\(\operatorname{Spin}^c\) structure. Its expected dimension is
\((8-2\chi-3\sign)/4=0\), so its invariant is an integer.
At zero perturbation neither class
has a wall for any metric, since a vector of positive square cannot
be orthogonal to the self-dual line. Charge conjugation interchanges
the two structures at zero perturbation and preserves the absolute
count after a generic small perturbation. It follows that the
number
\[
 \mathcal I(M)=|\SW_{\rm small}(M,\mathfrak s)|,\qquad
                   c_1(\det\mathfrak s)^2=8 ,
\]
depends only on the oriented diffeomorphism type of \(M\). In particular
it is independent of the surgery marking and of a homology orientation.

\begin{theorem}\label{thm:familysw}
For \(n\ge0\) the invariant of \(N_n\) is \(\mathcal I(N_n)=|4n-1|\).
The \(N_n\) are pairwise distinct as oriented smooth manifolds.
For \(n\ge1\), \(N_n\) admits no symplectic form inducing the surgery
orientation. The surgeries on \(T\) produce infinitely many exotic
smooth types even after forgetting orientation.
\end{theorem}

\begin{proof}
For \(k=0,1,2\) consider the auxiliary fillings
\(M_k=C(m+k\ell)\). These are Luttinger surgeries in the Lagrangian
framing \cite{ADK}, with \(M_0=Y\). Their symplectic forms agree with
\(\omega\) on \(C\). Their fundamental groups are cyclic of orders
\(1,3,5\), respectively, by \eqref{eq:peripheralsurgery}. Each has
\(b^+=1\) since its Euler characteristic is four and its signature zero.

For any of \(M=M_k,N_n\), the meridian of its filling has nonzero
image in \(H_1(C;\R)\). The boundary map \(H_2(M,C;\R)\to H_1(C;\R)\)
therefore takes a generator to a nonzero class. Exactness shows
that intersection with the core of \(M\) is zero. Restriction gives
an identification
\[
 H^2(M;\R)\ \cong\
 V=\ker\big[H^2(C;\R)\longrightarrow H^2(\partial C;\R)\big].
\]
Indeed its kernel is spanned by the vanishing core dual, and each
class of \(V\) extends by zero from a relative lift. Conversely every
class of \(M\) vanishes on the filling since the core is zero
in real homology. Representatives supported in the interior of \(C\)
compute the common intersection pairing on \(V\). In particular
\(b^+(C)=1\).

Let \(\mathfrak s_C\) denote the restriction of the canonical
\(\operatorname{Spin}^c\) structure of \((Y,\omega)\) to \(C\).
Its restriction to \(\TT^3\) has trivial determinant, since \(TY|_T\)
is the complexification of the trivial tangent bundle \(T\widetilde F\).
There is just one such boundary structure, since \(H^2(\TT^3;\Z)\)
has no two-torsion. It is the restriction of the product structure
on \(\TT^2\times D^2\), so \(\mathfrak s_C\) extends over each filling.
For an oriented primitive slope \(s\), let \(S(s)\) be the sum of the
invariants over these extensions. Use homology orientations induced
from the exterior and corresponding chambers in the sense of
\cite[Remark~1.2]{MMS}. The common positive cone is the one containing
the symplectic classes of the \(M_k\), which agree in \(V\). The
canonical determinant classes of the \(M_k\) also agree there, since
the symplectic forms agree on \(C\). Their common class \(c\) has
square eight and pairs negatively with the symplectic class by
Theorem~\ref{thm:main}. Consequently the small-perturbation
chamber is the Taubes chamber on all three auxiliary fillings.
More explicitly, choose the convention in which the Taubes chamber
has negative discriminant. At zero perturbation the discriminant has
the sign of \(c\cdot H\), which is negative for every period point
\(H\) in the chosen cone. The same criterion gives corresponding
small chambers on the \(N_n\) through the common space \(V\).

In the Taubes chamber the canonical structure contributes a unit.
Every other extension on \(M_k\) differs from it by tensoring with
a nontrivial torsion line bundle, by injectivity of real restriction.
For completeness, Taubes's \(b^+=1\) correspondence applies to all
these twists, since a torsion class pairs to zero with every
exceptional sphere \cite[Theorem~2]{TaubesGr}. A nonempty
pseudoholomorphic current has positive symplectic area. Thus a
nonzero torsion twist has no contribution, while the zero twist
counts the empty current. We obtain
\begin{equation}\label{eq:threeunits}
       |S(m)|=|S(m+\ell)|=|S(m+2\ell)|=1 .
\end{equation}
The torus-surgery formula of Morgan--Mrowka--Szab\'o
\cite[Theorem~1.1]{MMS} gives integers \(A,B\) such that
\(S(pm+q\ell)=pA+qB\) for the primitive slopes under consideration.
Reversing a slope reverses the induced sign of the sum and preserves
its absolute value.
By \eqref{eq:threeunits} the arithmetic progression
\(A,A+B,A+2B\) takes values in \(\{-1,1\}\). Hence \(B=0\) and
\(|A|=1\).

For \(s=s_n\) there is just one extension of \(\mathfrak s_C\).
Two extensions differ by a line bundle in the kernel of integral
restriction. That kernel is generated by the core dual, which vanishes
by Proposition~\ref{prop:familytop}. The determinant of this extension has
square eight by the common intersection pairing on \(V\). We conclude that
\[
           \mathcal I(N_n)=|S(s_n)|=|4n-1|.
\]
The numbers \(1,3,7,11,\ldots\) distinguish the oriented smooth
structures. At most two of these can represent any one unoriented
diffeomorphism type.

For \(n\ge1\) the small-chamber count has absolute value at least
three. Since \(b_1=0\), \(b^+=1\), and the expected dimension is zero,
the wall-crossing formula of Li and Liu \cite[Proposition~1.1]{LiLiu} changes the signed count by
one in absolute value. Hence both chambers have absolute count at
least two, for either possible determinant of square eight. A
symplectic form inducing this orientation would supply just such a
determinant and give absolute count one in its Taubes chamber.
This proves the obstruction. The standard product is symplectic in
both orientations, so each \(N_n\), \(n\ge1\), has an exotic smooth
structure. The original \(N_0=Y\) is exotic by Theorem~\ref{thm:main}
and the classification of symplectic ruled surfaces.
\end{proof}

\appendix
\section{Coordinate choices for the smooth gluing}\label{app:choices}
The numerical cutoffs in \cite{archive} specify tubes and their
overlaps in the smooth manifold, before a metric is chosen.
We give them here to specify the model to which we apply
Theorem~\ref{thm:meridian}.

\paragraph{The tubular charts.}
Choose \(c_0>0\) sufficiently small and then \(T_0\)
large enough that the tube charts below meet only in the indicated
crossings of \eqref{eq:corners}. The existence of these parameters is
\nolinkurl{eventuallyTubeAtlas_of_facts} in \texttt{TubeAtlasSymmetry}
of \cite{archive}.
Put \(r_0=e^{100-T_0}\). For the smooth cutoffs define \(H(x)\) by
\[
 h_0(x)=
 \begin{cases}e^{-1/x}&x>0,\\ 0&x\le0,\end{cases}
 \qquad H(x)=\frac{h_0(x)}{h_0(x)+h_0(1-x)} .
\]
In the notation for puncture coordinates in Section~\ref{sub:tubes}, put
\[
\begin{gathered}
 \beta(x)=H(2-x),\qquad \chi_0(w)=\beta(|w-1|^2/c_0^2),\\
 B_k(w)=1-\beta(k/|w|^2)-w\bigl(1-\beta(k|w|^2)\bigr),\\
 a_0=\chi_0(w)p(1+w),\qquad
 b_0=(1-\chi_0(w))B_{16}(w)+\chi_0(w)(1-2w),\qquad
 q_0=\frac{4wp}{2-pb_0}.
\end{gathered}
\]
The first pair of charts into the pencil of \eqref{eq:U} is
\begin{align}
 \Psi_{V_0}(p,w)&=\left(p,\frac{p(4w+a_0)}{2(2(w-1)+a_0)}\right),\nonumber\\
 \Psi_{H_0}(p,w)&=\bigl(w(1-\chi_0(w)q_0/2),\,1-q_0/2\bigr).
 \label{eq:twocharts}
\end{align}
For subscript \(j\), postcompose the corresponding map with the
\(j\)-th power of \((t,v)\mapsto(-1/t,(v-1)/t)\).
In both charts \(w\in\pants\). The respective bounds on \(p\) are
\begin{equation}\label{eq:tubedomains}
 0<|p|<r_0\sqrt{\chi_0(w)|z_1(w)|+(1-\chi_0(w))c_0},\qquad
 0<|p|\max(1,|w|)<r_0 .
\end{equation}
At a pole of a factor multiplied by a cutoff that vanishes nearby,
extend the product by zero.

\paragraph{Widths of the overlaps.}
For these fixed tubes take
\[
     L\ge1000T_0,\qquad h=L/1000,\qquad
     R_{\rm in}=30h,\qquad R_{\rm out}=40h .
\]
The first inequality places the gluing circles well inside the
original tubes. The second fixes the half-width of their collars.
The last two numbers give the squares where the old charts end and
the added torus chart ends, with an open overlap between them.
In the proof of Lemma~\ref{lem:location} the width estimates are
\(2h/L<1/4\) and \(R_{\rm out}/L<2/9\). The construction on the
periodic face also requires that \(h/L\) fit within the intervals
where the phase is constant.

\paragraph{Framings and twists.}
For the vertical charts in \eqref{eq:mark} use
\(\rho(x)=xH(x-4)\). On the horizontal charts use
\[
 \kappa(w)=\frac{B_{10^4}(w)}
 {1-\tfrac12\beta(10^4|w-1|^2)(1-w)},\qquad
 \nu(s)=-\tfrac{\pi}{2}\sign(s)H(|s|-1).
\]
For \eqref{eq:fold} take
\[
 \tau(\theta)=H\left(\frac{\theta-2}{14/5-2}\right)
       \quad(0\le\theta\le2\pi),\qquad
 \alpha(x)=\tfrac12 H(4x-1/2)\quad(0\le x\le1/2).
\]
Extend by \(\tau(\theta+2\pi)=\tau(\theta)+1\) and
\(\alpha(x+1/2)=\alpha(x)+1/2\). Then \(\alpha\) is constant within
\(1/8\) of each half-integer, which gives the room needed in
Section~\ref{sub:shear}. The radial coordinate \(s/L\) is odd and
strictly increasing, and increases by one under \(s\mapsto s+L\).
It is within \(1/8\) of zero on \(|s|\le1\) and within \(1/100\) of
\(1/2\) on \(|s-L/2|\le L/100\).
These are the bounds defining an admissible radial coordinate in the
archive's \texttt{BubbleGluingData}.

At fixed admissible \(L\), the smooth type of the marked gluing
is independent of these profile choices. Indeed the odd radial
coordinates with positive derivative, the stated period and the
archive's bounds \(1/8\) on the two indicated intervals form a
convex set. The monotonicity, endpoint and
translation conditions on each twist profile are likewise preserved
by linear interpolation. In the interpolating radial coordinate
\(a_t(s)\), the fold has radial part
\(a_t^{-1}(-a_t(s)-\tau_t(\theta)+j)\), smooth in all the variables.
The collar maps thus give a smooth family of gluings. One can truncate
inside the open overlaps uniformly over the parameter interval,
so the projection of the resulting family is a proper submersion.
In the marked tube the meridian and the longitude vary with the
normal disk and the base oval, respectively. Lift the parameter
vector field in these product coordinates, extend by a partition of
unity, and average under the involution. Its flow identifies the
endpoint manifolds, their involutions and their peripheral markings.
The same identification consequently extends over the prescribed
torus filling.

\section{Equations for the quartic and its nodes}\label{app:quartic}
In the coordinates of Section~\ref{sec:pencil} put \(A=TH\) and
\(B=V(V-T-H)\). The five cubics
\[
             [TA:HA:VA:TB:HB]=[a:b:c:d:e]
\]
are a basis of the cubics through \(o,p_0,p_1,p_2,p_3\). They give
the anticanonical map of the blown-up plane. Their image and its
boundary divisor have equations
\begin{equation}\label{eq:S}
 S=\{ae=bd=c(c-a-b)\}\subset\PP^4,\qquad
 \cD=S\cap\{d(e+b)=0\}.
\end{equation}
Indeed the cubics have no common zero after the five blowups. They
contract \(C_0,C_\infty\) to \([0:0:0:0:1]\) and \([0:0:0:1:0]\),
respectively. On \(H=1\) the divisor equation pulls back to
\(t\,v(v-1)(v-t)(v-t-1)=0\). Conversely \(d,e\) are nonzero on
\(S\setminus\cD\), where \(t=d/e\) and \(1/v=(c-a-b)/d\).
The line \(a=b=c=0\) is \(E_*\), joining the two nodes.

For the local chart at \(s_0\) put \(e=1\). The first equation in
\eqref{eq:S} gives \(a=bd\), and the second reads
\[
                    b\{d+c(1+d)\}=c^2 .
\]
Thus the uniformizing cover has \(b=\upsilon^2\),
\(d+c(1+d)=\xi^2,\ c=\xi\upsilon\), with simultaneous sign change in
\(\xi,\upsilon\). In the \(V_0\) chart of \eqref{eq:twocharts} at
the puncture \(w=1\), put \(z=z_1(w)\). Then
\[
   p=t=d=\frac{\xi(\xi-\upsilon)}{1+\xi\upsilon},\qquad
   v=\frac{\xi}{\upsilon}=\frac p2+\frac{p}{z+p}.
\]
Solving gives \(z\) equal to \((\xi-\upsilon)^2\) times a holomorphic
unit. Consequently \(y=\sqrt z\) and \(x=p/y\) are holomorphic axis
coordinates on the cover, with \(z=y^2,\ z'=x^2,\ p=xy\) as used in
Section~\ref{sub:tubes}. The order-four symmetry of the pencil
interchanges the two nodes.

\end{document}